\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Unbounded generator degree for complete Poisson-commutative subalgebras},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Lie-Poisson brackets and polynomial isotropic matrices},
  pdfkeywords={Poisson-commutative subalgebras, nilpotent Lie algebras,
    solvable Lie algebras, alternating forms}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Pf}{Pf}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\sol}{\mathfrak s}
\newcommand{\forms}{\Lambda^2 V^*}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\trans}{\mathsf T}
\title{Unbounded generator degree for complete\\
Poisson-commutative subalgebras}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For each positive integer \(d\), the symmetric algebra of the free
two-step nilpotent Lie algebra on \(n\) generators contains no complete
Poisson-commutative subalgebra generated in degrees at most \(d\) once
\(n\) is sufficiently large. We require only Lie--Poisson commutativity
and allow inhomogeneous generators over any field of characteristic
zero. Of the \(\binom n2+\lceil n/2\rceil\) algebraically independent
polynomials required for completeness, the central coordinates supply
\(\binom n2\). Under the degree bound, the maximum number of further
independent polynomials in involution equals the largest rank of
a polynomial matrix \(F(Z)\) of degree at most \(d-1\) whose columns
are mutually isotropic for the generic alternating form \(Z\).
After homogenization we decompose the coefficient tensor into
products indexed by partitions of its slots. Isotropy forces each
product to contribute at most one to the rank. An explicit recursive
function of \(d\) alone bounds the number of products. For a fixed
field and degree bound we obtain a stabilization threshold for the
maximum rank.
Pfaffians along a flag give complete families in degrees at most
\(\lceil n/2\rceil\). The obstruction to bounded degree persists in
extensions of bounded codimension, including a sequence of centerless
nonnilpotent solvable Lie algebras.
\end{abstract}

\section{The degree question}\label{sec:intro}

Can one bound the degrees in a complete family of polynomials in
involution on the dual of a solvable Lie algebra independently of
its dimension? A conjecture attributed to Milovanov asserts that
linear and quadratic polynomials suffice
\cite[p.~1755, Conjecture~2]{Korotkevich}.
Ooms \cite{Ooms} verified the conjecture for complex nilpotent Lie
algebras of dimension at most seven. We prove that no uniform bound
exists even for free two-step nilpotent Lie algebras.

Consider first the free two-step nilpotent Lie algebra on three
generators. Write \(x_1,x_2,x_3\) for the corresponding linear
functions and \(z_{ij}=\{x_i,x_j\}\) for their central brackets.
The three central coordinates and \(x_1\) are one function short of
a complete family. Every linear function commuting with them belongs
to their span. Yet the quadratic \(z_{13}x_2-z_{12}x_3\) completes
the family. It depends on \(x_2\) when \(z_{13}\ne0\), and its
bracket with \(x_1\) is \(z_{13}z_{12}-z_{12}z_{13}=0\).

For \(n\) generators the central coordinates specify an arbitrary
alternating form \(Z\). To complete them we need \(\lceil n/2\rceil\)
generically independent \(x\)-gradients spanning an isotropic subspace
for \(Z\). For a single form this is elementary linear algebra.
The difficulty lies in choosing the vectors polynomially as the form
varies. We show that at any fixed degree only a bounded number of
independent directions can be obtained, however large \(n\) becomes.

Let \(K\) be a field of characteristic zero and \(\g\) a finite-dimensional
Lie algebra over \(K\). The Lie--Poisson bracket on
\(S(\g)=K[\g^*]\) is determined by \(\{u,v\}=[u,v]\) for \(u,v\in\g\)
and the product rule in each argument. For \(\xi\in\g^*\), put
\(B_\xi(u,v)=\xi([u,v])\) and write
\[
 \ind\g=\min_{\xi\in\g^*}\dim\ker B_\xi,\qquad
 c(\g)=\frac{\dim\g+\ind\g}{2}.
\]
A pairwise commuting family \(\mathcal F\subseteq S(\g)\) is \emph{complete}
if \(\trdeg_K K[\mathcal F]=c(\g)\). For \(d\ge1\), let \(m_d(\g)\)
be the largest transcendence degree of a Poisson-commutative
subalgebra of \(S(\g)\) generated by polynomials of total degree
at most \(d\). Set
\[
 d(\g)=\min\{d\ge1:m_d(\g)=c(\g)\}.
\]
At a generic covector the differentials of polynomials in involution
span an isotropic subspace for \(B_\xi\). Passing to the quotient by
the radical gives the dimension bound
\(\ind\g+\tfrac12(\dim\g-\ind\g)=c(\g)\). The differential criterion
recalled in Section~\ref{sec:red} therefore yields \(m_d(\g)\le c(\g)\).
Moreover, \(m_d(\g)\) is nondecreasing in \(d\).

Every linear coordinate has degree one. We bound only the degrees of
the generators, which may be inhomogeneous, redundant or infinite in
number. We prescribe no member of the family and require involution
only for the Lie--Poisson bracket. Sadetov's theorem on the
Mishchenko--Fomenko conjecture guarantees a complete family over \(K\)
\cite[Theorem~1.1]{Bolsinov}. We construct one explicitly for each
of the two series below.

\subsection*{Two series of Lie algebras}

For \(V=K^n\), let
\[
 L_n=V\oplus\Lambda^2V,\qquad
 [v,w]=v\wedge w\quad(v,w\in V),\qquad [L_n,\Lambda^2V]=0.
\]
The Jacobi identity follows from the centrality of all brackets.
For \(n\ge2\) this is the free two-step nilpotent Lie algebra on
\(n\) generators. We include \(L_1=K\) and put \(N=\binom n2\) and
\(b=\lceil n/2\rceil\).

\begin{theorem}\label{thm:free}
For all \(n,d\ge1\), with \(R\) given by \eqref{eq:rec} below,
\begin{equation}\label{eq:main}
 c(L_n)=N+b,\qquad
 N+\min\{d,b\}\le m_d(L_n)\le N+\min\{R(d-1),b\}.
\end{equation}
For fixed \(K\) and \(d\), the difference \(m_d(L_n)-N\) is constant for
\(n\ge(2d-1)R(d-1)\). In particular \(d(L_n)\to\infty\) as
\(n\to\infty\).
\end{theorem}

The same function \(R\) works over every ground field of characteristic
zero. Put \(R(0)=1\). For each \(D\ge1\), fix \(p=2D+2\)
and \(L=2p\) throughout the recursion
\begin{equation}\label{eq:rec}
\begin{aligned}
 A(m)&=[L(m+1)]^L, & G(m)&=m+p\,p!\,A(m),\\
 H_1(m)&=m, &
 H_j(m)&=H_{j-1}\bigl((G\circ H_{j-1})^{\circ m}(m)\bigr)
             \quad(2\le j\le p),\\
 R(D)&=A\bigl(H_p(p!)\bigr).
\end{aligned}
\end{equation}
Here \(m\) is a nonnegative integer and \(f^{\circ m}\) denotes
\(m\)-fold iteration, with \(f^{\circ 0}\) the identity. The parameters
\(p,L\) count the slots in the coefficient tensor of a polynomial
matrix and in the tensor product of two copies, respectively.

For every integer \(k\ge2\), Theorem~\ref{thm:free} gives the
explicit bounds
\begin{equation}\label{eq:family}
 n_k=2R(k-2)+1,\qquad
 \g_k=L_{n_k},\qquad
 k\le d(\g_k)\le R(k-2)+1 .
\end{equation}
Indeed, \(b=R(k-2)+1\) here, so \(m_{k-1}(\g_k)\le c(\g_k)-1\)
and \(m_b(\g_k)=c(\g_k)\). The dimension is \(n_k(n_k+1)/2\).
The first example is \(L_3\).

The phenomenon persists for Lie algebras with trivial center.
Indeed, adjoining the grading derivation removes the center without
changing the transcendence degree required for completeness.

\begin{theorem}\label{thm:sol}
For \(n\ge2\), let \(\sol_n=Kh\ltimes L_n\), where
\[
 [h,v]=v\quad(v\in V),\qquad [h,z]=2z\quad(z\in\Lambda^2 V).
\]
These Lie algebras are centerless, solvable and nonnilpotent. They satisfy
\[
 c(\sol_n)=N+b,\qquad m_d(\sol_n)\le N+1+R(2d-2)
 \quad(d\ge1).
\]
Consequently \(d(\sol_n)\to\infty\). In particular
\(d(\sol_{2R(2k-4)+3})\ge k\) for every \(k\ge2\).
\end{theorem}

In \cite{PW} we computed \(m_1,m_2,m_3\) for the \(15\)-dimensional
algebra \(L_5\) and obtained \(11,12,13\), respectively. Thus \(L_5\)
requires degree three. Theorem~\ref{thm:free} is independent of this
calculation. The dimensions in \eqref{eq:family} grow very rapidly.
Both the least dimension for a prescribed degree threshold and the
sharp asymptotics of \(d(L_n)\) remain open. One may also ask whether
\(d(\g)\) is unbounded among Frobenius Lie algebras, i.e., those
with \(\ind\g=0\).

\subsection*{The radical and the family of differentials}

Every maximal isotropic subspace contains the radical. For odd \(n\)
the radical of the generic form on \(V\) is a line and gives rise
to a Casimir, as in Sachkov's description of the real free two-step
algebras \cite{Sachkov}. Can the degree of this Casimir give the
desired lower bound?

Consider again the three-generator example. With
\(z_{ij}=Z(e_i,e_j)\) in the standard basis, the generic radical
is spanned by
\[
 (z_{23},-z_{13},z_{12})
   =z_{23}e_1-(z_{13}e_2-z_{12}e_3).
\]
The two \(x\)-gradients \(e_1\) and \(z_{13}e_2-z_{12}e_3\) span a
maximal isotropic plane, although generically neither lies in the
radical. The coefficient of the first gradient varies with the form.
A degree estimate for the Casimir alone cannot exclude the
possibility that its gradient is a linear combination of gradients
of lower degree.

We therefore study the whole matrix of gradients. Section~\ref{sec:red}
reduces the problem to bounding the rank of a polynomial matrix
with mutually isotropic columns. Two slots of its coefficient tensor
record the column label and the output vector. In Section~\ref{sec:split}
we decompose the tensor into products whose number is bounded in
terms of the degree alone. If the two slots belonged to the same
factor or were linked by a chain of contractions, a nonzero tensor
square would survive in the polarized bracket (Section~\ref{sec:rank}).
Thus each product contributes at most one to the rank.

Section~\ref{sec:free} gives the complementary construction by
Pfaffians. In Section~\ref{sec:ext} we pass to extensions by
intersecting the span of the differentials with the free subalgebra.
Its codimension controls the loss of rank and the increase in degree.

\section{From commuting polynomials to isotropic matrices}\label{sec:red}

Write a covector of \(L_n\) as \((x,Z)\in V^*\oplus\forms\).
In a basis \(e_1,\ldots,e_n\) of \(V\), put \(x_i=x(e_i)\) and
\(z_{ij}=Z(e_i,e_j)\). We take the \(z_{ij}\) with \(i<j\) as
independent coordinates and extend by skew symmetry. Since the
\(z_{ij}\) are central in \(S(L_n)\), we have
\begin{equation}\label{eq:poisson}
 \partial_x f=\sum_i\frac{\partial f}{\partial x_i}e_i,\qquad
 \{f,g\}=Z(\partial_x f,\partial_x g).
\end{equation}
In particular, the kernel of \(B_{(x,Z)}\) is
\(\rad Z\oplus\Lambda^2V\). Splitting off nondegenerate planes
successively shows that the rank of \(Z\) is even. The form pairing
consecutive disjoint basis vectors has rank \(2\lfloor n/2\rfloor\).
Hence
\[
 \ind L_n=N+n-2\lfloor n/2\rfloor,\qquad c(L_n)=N+b.
\]
The minor on the first \(2\lfloor n/2\rfloor\) indices is nonzero at
this form. Thus the generic form over \(K(Z)=K(z_{ij}:i<j)\) has
maximal rank as well. In the quotient by its radical, the image of
an isotropic subspace lies in its own orthogonal complement. The
quotient is nondegenerate of dimension \(2\lfloor n/2\rfloor\), so
the original subspace has dimension at most
\(\dim\rad Z+\lfloor n/2\rfloor=b\).

For \(D\ge0\), let \(r_D(n)\) be the maximum rank over \(K(Z)\) of a
matrix \(F(Z)\) with any finite number of columns in \(V\otimes K[Z]\),
of total degree at most \(D\) in the entries of \(Z\), satisfying
\begin{equation}\label{eq:iso}
                   F(Z)^{\trans} Z F(Z)=0 .
\end{equation}
Here \(Z\) also denotes the matrix of the form. The maximum exists
since all ranks lie between \(0\) and \(b\). We can attain the maximum
transcendence degree using just the central coordinates and polynomials
linear in \(x\). Indeed, the following formula for \(m_d(L_n)\)
holds even when we allow arbitrary dependence on \(x\) within the
degree bound.

\begin{proposition}\label{prop:reduction}
For all \(n,d\ge1\),
\begin{equation}\label{eq:reduce}
                  m_d(L_n)=N+r_{d-1}(n).
\end{equation}
\end{proposition}

\begin{proof}
A maximal algebraically independent subfamily of the generators has
at most as many members as there are variables. All other generators
are algebraic over the field generated by this subfamily. We may
therefore assume the family finite.

Recall that its transcendence degree equals the rank of its Jacobian
over the rational function field. Indeed, for a dependent subfamily
differentiate a nonzero relation of least total degree. Some partial
derivative is nonzero in characteristic zero and, by minimality,
remains nonzero upon substitution. We obtain a nontrivial linear
relation among the differentials.

Conversely, extend an algebraically independent subfamily to a
transcendence basis by adjoining coordinates. The derivations with
respect to the members of this basis extend to the rational function
field. Indeed, at each algebraic adjunction of a root \(u\) with
minimal polynomial \(P\), the rule
\[
                  \delta u=-\frac{(\delta P)(u)}{P'(u)}
\]
preserves the defining relation. Here \(\delta P\) denotes
differentiation of the coefficients, and separability ensures that
the denominator is nonzero. Evaluating a linear relation among the
differentials on these derivations in turn shows that every
coefficient vanishes.

Take commuting polynomials of degree at most \(d\) and transcendence
degree \(t\). Arrange their differentials as columns and delete the
\(N\) rows corresponding to the \(z_{ij}\). The matrix of
\(x\)-gradients has rank at least \(t-N\) over \(K(x,Z)\).

To obtain a matrix of the same rank over \(K(Z)\), it suffices to
specialize \(x\) at a common point \(x_0\in V^*\). Indeed, expand
a nonzero minor of maximal order in \(Z\) with coefficients in
\(K[x]\). Choose \(x_0\) where one of the nonzero coefficients
does not vanish, as we may since \(K\) is infinite. All larger
minors vanish identically, and in rank zero any point will do.
Since the form in \eqref{eq:poisson} is unaffected by the
specialization, the columns remain mutually isotropic. Differentiation
has lowered the degree bound to \(d-1\). Hence \(t\le N+r_{d-1}(n)\).

Conversely, choose independent columns \(F_1,\ldots,F_r\) of a matrix
attaining \(r=r_{d-1}(n)\). The polynomials
\[
                 z_{ij}\quad(i<j),\qquad x(F_i(Z))\quad(1\le i\le r)
\]
have degree at most \(d\) and commute by \eqref{eq:poisson}.
Placing the \(z\)-rows first, we obtain a block triangular matrix
of differentials with diagonal blocks \(I_N\) and the matrix of
columns \(F_i\). Its rank is \(N+r\), as required.
\end{proof}

A single nonzero constant column is isotropic, whereas two independent
constant columns have pairing one for a suitable alternating form.
Thus \(r_0(n)=1\). Also \(r_D(1)=1\) for every \(D\).

For \(n\ge2\) and \(D\ge1\) we shall reduce the rank problem to the
homogeneous case. Simply taking the highest homogeneous part of each
polynomial may lower the rank. On \(L_3\) put
\(r=z_{23}x_1-z_{13}x_2+z_{12}x_3\) and consider
\[
                  f=x_1+z_{12}x_2,\qquad g=(1+z_{23})f+r .
\]
By the radical calculation in Section~\ref{sec:intro}, we have
\(\{f,g\}=0\), although \(\{x_1,g\}=(1+z_{23})z_{12}^2\).
At \(z_{13}=1,\ z_{12}=z_{23}=0\) the \(x\)-gradients are
\(e_1,e_1-e_2\), hence generically independent. The leading forms
\(z_{12}x_2\) and \(z_{23}z_{12}x_2\) have proportional
\(x\)-gradients.

We therefore homogenize all entries with the same linear form,
chosen so as to preserve a minor of maximal order. For \(F\) of
positive rank take \(Z_0\ne0\) where a minor of order
\(\rank_{K(Z)} F\) is nonzero. Such a point exists since \(K\) is
infinite and \(\dim\forms>0\). Choose \(\ell\in(\forms)^*\) with
\(\ell(Z_0)=1\). Then
\[
                    \widetilde F(Z)=\ell(Z)^D F(Z/\ell(Z))
\]
has polynomial entries homogeneous of degree \(D\) and agrees with
\(F\) at \(Z_0\). On \(\ell\ne0\) the pairing of its columns is
\(\ell^{2D+1}\) times that of \(F\) evaluated at \(Z/\ell(Z)\).
It therefore vanishes identically. The chosen minor remains nonzero
and all larger minors still vanish. The zero matrix needs no change.

Polarizing the isotropy relation now gives an identity among products
of two copies of the coefficient tensor. To use this identity we
must determine which products can cancel.

\section{Separating products of tensors}\label{sec:split}

An identity among products of tensors need not hold separately for
each partition of the slots. A two-slot factor \(a\otimes b\) can
also be written as a product of one-slot factors \(a,b\). Less
trivially, there are relations involving only two-slot factors.
On four copies of a two-dimensional space put
\(\varepsilon_{ij}=a_i b_j-b_i a_j\), where \(a_i,b_i\) denote the
copies of a fixed basis. Then
\[
 \varepsilon_{12}\varepsilon_{34}
 -\varepsilon_{13}\varepsilon_{24}
 +\varepsilon_{14}\varepsilon_{23}=0 .
\]
Apply the functionals dual to \(a,b\) in slots \(3,4\), respectively.
The three terms become \(\varepsilon_{12}\), \(b_1a_2\) and
\(-a_1b_2\). Thus the relation itself tells us how to replace a
factor by products on smaller blocks. By repeating this operation
we shall retain the given tensor while making the basis products
linearly independent on admissible sets of up to twice as many slots.

\subsection*{Block spaces and the product map}

To each slot of a finite labelled set \(S\) assign one of two
finite-dimensional spaces \(V,U\). Write \(W(S)\) for their tensor
product and put \(W(\varnothing)=K\). Relabelling permutes tensor
factors without signs. For \(p\ge2\) consider subspaces
\[
 E_{a,e}\subseteq V^{\otimes a}\otimes U^{\otimes e},
 \qquad e\in\{0,1\},\qquad 1\le a+e\le p,
\]
invariant under permutations of slots of the same kind. Thus we have
a well-defined copy \(E(B)\subseteq W(B)\) on each block \(B\) with
\(a\) slots of kind \(V\) and \(e\) of kind \(U\), regardless of their
order. Set \(E(B)=0\) for every other nonempty block type. Placing
the factors on their labelled slots defines the product map
\begin{equation}\label{eq:product}
 \mu_S\colon \cE(S)=
 \bigoplus_{\pi\ \text{partition of }S}
          \ \bigotimes_{B\in\pi} E(B)
 \longrightarrow W(S).
\end{equation}
For the empty set this is the identity of \(K\). In the lemma below
\(p\) is any integer at least two, since the definitions of
\(A,G,H_j\) in \eqref{eq:rec} use only \(p\) and \(L=2p\).

\begin{lemma}[Separation of products]\label{lem:split}
Let \(T\in W(S_0)\), where \(|S_0|=p\) and exactly one slot carries
\(U\). Write \(L=2p\) and use the functions in \eqref{eq:rec} with
this \(p,L\). There are block spaces with the following properties.
\begin{enumerate}
\item \(T\in\im\mu_{S_0}\).
\item \(\mu_S\) is injective for every \(S\) of size at most \(L\)
with at most two \(U\)-slots.
\item \(\sum_{a,e}\dim E_{a,e}\le H_p(p!)\), counting each type once.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with the span of the permutations of \(T\) preserving the slot
kinds and set all other block spaces equal to zero. The sum of their
dimensions is at most \(p!\). At any stage let \(m\) be this sum and
choose bases of the block spaces. For \(|S|\le L\), there are at most
\(A(m)\) basis products in \(\cE(S)\). Indeed, order \(S\)
and encode a partition by assigning to each slot the first member
of its block. There are at most \(L^L\) partitions and at most
\((m+1)^L\) choices of basis factors for each.

If injectivity fails, choose a smallest set among those in part~2
admitting a relation \(0\ne q\in\ker\mu_S\). In the support of \(q\)
choose a block \(B\) of largest size \(j\). We shall split a factor
on \(B\). Since the summand for the partition into singletons maps
injectively, \(j\ge2\).

Collect the terms of \(q\) in which \(B\) occurs as an entire
block. Their sum is a nonzero element of
\[
                         E(B)\otimes\cE(S\setminus B).
\]
By minimality it remains nonzero under \(1\otimes\mu_{S\setminus B}\),
since \(S\setminus B\) is still admissible. Hence we can contract
the slots outside \(B\) to obtain a nonzero \(t\in E(B)\). We may
use a product of linear functionals for this contraction, since
products of dual basis elements span the dual tensor space.

Apply the same contraction to \(\mu_S(q)=0\). Every other partition
in the relation cuts \(B\) into at least two nonempty pieces. Indeed,
a block containing \(B\) would coincide with \(B\) by maximality
of \(j\). Since the functional is a product, each block \(B'\) meeting
\(B\) contributes a factor on \(B'\cap B\), and each block disjoint
from \(B\) a scalar. Thus \(t\) is a sum of at most \(A(m)\) products on
strictly smaller blocks.

Let \(M\) be the span of the orbit of \(t\) under permutations of
\(B\) preserving the slot kinds. In the corresponding block space
retain an invariant complement to \(M\). Indeed, average any
projection onto \(M\) over the finite group by conjugation. The
average maps into \(M\), fixes \(M\) pointwise and has invariant
kernel. Division by the group order is possible over \(K\).

Adjoin each new factor and its permutations preserving the slot
kinds to the appropriate smaller block space. All types arising
from subsets of \(B\) are admissible. The expression for \(t\)
transports to its orbit, so the part of any old factor in \(M\)
can be expanded on smaller blocks. Every old product is thus a sum
of products on refinements of its partition. In particular \(T\)
remains in the image. The new dimension sum is bounded by \(G(m)\),
since there are at most \(A(m)\) products, each with at most \(p\)
factors admitting at most \(p!\) permutations each.

Call this a change of size \(j\). It removes the nonzero space \(M\)
at size \(j\) and adds factors only at smaller sizes. The tuple of
dimension sums for sizes \(p,p-1,\ldots,1\) thus decreases strictly
in lexicographic order, so the procedure terminates.

It remains to bound the dimensions. For changes of sizes at most
\(j\) and initial dimension sum at most \(m\), we claim that every
subsequent sum is at most \(H_j(m)\). Note that the functions
in \eqref{eq:rec} are nondecreasing and dominate the identity,
by induction on \(j\).

For \(j=1\) there are no changes. For \(j>1\) at most \(m\) changes
of size \(j\) can occur, since each reduces the dimension sum at
that size and smaller changes leave it fixed. By induction, a
sequence of smaller changes followed by one of size \(j\) takes a
bound \(v\) to \(G(H_{j-1}(v))\). Allowing for a final sequence of
smaller changes and using all \(m\) iterations gives the bound
\(H_{j-1}((G\circ H_{j-1})^{\circ m}(m))=H_j(m)\).
The initial bound \(p!\) now gives the assertion.
\end{proof}

For each admissible \(S\), a tensor in \(\im\mu_S\) now has
well-defined \emph{partition components}, the images of the summands
of its unique preimage in \(\cE(S)\). Each may be a sum of products.
By \eqref{eq:product} and injectivity, relabelling transports these
components, and tensor products on disjoint sets correspond to unions
of partitions whenever the combined set is admissible. Thus we can
project onto chosen partitions \emph{before} contraction, even if the
contracted components are linearly dependent.

\section{The rank bound for a generic alternating form}\label{sec:rank}

The pairing of two columns of degree \(D\) involves \(2D+1\) copies
of the alternating form. Polarization treats them all alike.
We shall see how to recognize the copy that pairs the outputs
by examining the partitions of the slots.

\begin{lemma}\label{lem:rank}
Let \(Z\) be the generic alternating form on \(V\) and \(D\ge1\).
If the entries of \(F(Z)\) are homogeneous of degree \(D\) and
\(F(Z)^{\trans}ZF(Z)=0\), then
\[
                       \rank_{K(Z)} F(Z)\le R(D)
\]
independently of \(\dim V\) and the number of columns.
\end{lemma}

\begin{proof}
We keep the two column labels in a fixed order throughout the
polarization. This order will determine the sign of the terms that
survive a suitable projection.

\subsection*{The coefficient tensor and its pairing}

For a matrix with \(q\) columns put \(U=(K^q)^*\), so that
\(F(Z)\in V\otimes U\) for each \(Z\). Its coefficient tensor \(T\)
has \(p=2D+2\) slots. A \(U\)-slot \(u\) records the column label
and a \(V\)-slot \(o\) the output. The remaining \(2D\) slots of
kind \(V\) form \(D\) ordered pairs, which we call edges. The tensor
is symmetric under permutations of the edges and alternating under
reversal of each edge. Contracting all edges with \(Z\) gives \(F(Z)\).

Indeed, to construct \(T\), represent \(z_{ij}\) by
\((e_i\otimes e_j-e_j\otimes e_i)/2\) and average the tensor for
each monomial over the orderings of its edges. Conversely, the
diagonal contraction determines \(T\) uniquely. The coefficient of
\(t_1\cdots t_D\) in \(F(\sum_i t_iZ_i)\) is \(D!\) times the
contraction with \(Z_1,\ldots,Z_D\) in order. We can divide by
\(D!\), and the coordinate description above shows that alternating
two-tensors pair nondegenerately with alternating forms. This
argument applies to any number of edges, leaving all unpaired
slots free.

Take two copies of \(T\) and join their outputs by a new edge
directed from the first output to the second. We now have \(2D+1\)
edges and two \(U\)-slots \(u_1,u_2\). Diagonal contraction gives
\(F(Z)^{\trans}ZF(Z)\) in \(U\otimes U\). Average over permutations
and reversals of the edges, with a factor of \(-1\) for each reversal.
This sign compensates for exchanging the arguments of \(Z\), so the
diagonal contraction is unchanged. The average is symmetric in the
edges and alternating on each edge. It therefore vanishes by
\eqref{eq:iso} and polarization.

Fix an order on the two slots of each edge. To group the terms of
the average, choose the joining edge \(e\), its direction
\(\delta\in\{+,-\}\), and a set \(I\) of \(D\) of the other edges.
Denote by \(T_1(e,\delta,I)\) the first copy, with column label
\(u_1\), output at the tail of \(e\), and internal edges \(I\).
The second copy \(T_2(e,\delta,I^c)\) has column label \(u_2\),
output at the head and the complementary \(D\) internal edges.
The complement is taken among the edges other than \(e\). Give all
internal edges their fixed orders. With \(\sigma(+)=1\) for the
fixed direction and \(\sigma(-)=-1\), we obtain
\begin{equation}\label{eq:bracket}
 \cB=\sum_{e,\delta,I}\sigma(\delta)\,
          T_1(e,\delta,I)\otimes T_2(e,\delta,I^c)=0 .
\end{equation}
Here the tensor factors occupy their indicated slots. Each choice
in \eqref{eq:bracket} accounts for \((2^D D!)^2\) equal signed terms
of the average, since reversal of an internal edge cancels its own
sign. Thus \(\cB\) is the average multiplied by
\(2(2D+1)\binom{2D}{D}\).

\subsection*{Separating the column label from the output}

Apply Lemma~\ref{lem:split} to \(T\). The same block spaces give
unique partition components for \(T\) and all the terms of
\eqref{eq:bracket}, since each term has \(2p\) slots, two of kind
\(U\). Associate a graph to each partition of the slots of \(T\).
Its vertices are the blocks, and each edge joins the blocks
containing its two slots. We allow loops, parallel edges and isolated
vertices. Mark the vertices containing \(u\) and \(o\), which may
coincide.

For a basis product we can contract the edges in each connected
component separately. Suppose the two marks lie in different
components. On contraction with \(Z\), the component of \(o\) gives
a vector in \(V\), that of \(u\) a vector in \(U\), and the others
give scalars. The resulting matrix is a scalar multiple of an outer
product and hence has rank at most one.

We claim that every partition with nonzero component in \(T\)
separates the two marks in this way.

Suppose, on the contrary, that some such partition connects \(u\)
to \(o\). Among all such partitions let \(s\) be the largest number
of edges in the connected component containing both marks. Choose
a partition attaining \(s\). As we may permute whole edges, assume
that this component uses edges \(1,\ldots,s\). Denote by \(M\) its
set of \(2s+2\) slots, including \(u,o\), and by \(\pi\) its partition
into blocks. Let \(P\) be the sum of the components of \(T\) indexed
by \(\pi\sqcup\rho\), where \(\rho\) runs over all partitions of the
remaining slots. At least one summand is nonzero, whence \(P\ne0\)
by injectivity of \eqref{eq:product}.

The reason for summing over \emph{all} outside partitions \(\rho\)
is that the resulting projection commutes with permutations and
reversals of the \(D-s\) outside edges. Thus \(P\) inherits the
signed symmetries of \(T\) on these edges. If every diagonal
contraction on them vanished, polarization would give \(P=0\).
Since \(K\) is infinite, we can choose an alternating form \(Z_*\)
such that contraction of just the outside edges gives
\begin{equation}\label{eq:C}
                        C=P[Z_*]\ne0\quad\text{in } W(M).
\end{equation}
If \(s=D\), this means \(C=P\).

\subsection*{Recovering the joining edge}

To see the role of maximality, suppose that \(s=1\) and the single
edge joins two distinct marked vertices. Joining the outputs of two
copies gives the path
\[
           u_1\ \text{---}\ o_1\ \text{---}\ o_2\ \text{---}\ u_2 ,
\]
where the symbols denote the vertices bearing the indicated slots.
Cutting an end edge separates the column labels just as cutting the
middle edge does. For \(D\ge2\) the count of edges alone permits
either cut, since one can distribute the outside edges to give each
copy \(D\) edges. But an end cut leaves two edges in one marked
component and none in the other, contrary to the maximality of \(s=1\).

In general, distinguish \(2s+1\) of the \(2D+1\) edges in
\eqref{eq:bracket}. Place one copy of the marked component on
\(s\) edges according to \(\pi\) and a second copy on another \(s\),
respecting the orders within edges. Take the tail and head of the
remaining distinguished edge \(e_0\), in its fixed direction, as
the outputs \(o_1,o_2\), with column labels \(u_1,u_2\), respectively.
Project \eqref{eq:bracket} onto the partitions containing the
prescribed blocks of both copies of \(\pi\). More precisely, on
\(\im\mu_S\) for the full slot set we retain the components indexed by
\[
                \pi_1\sqcup\pi_2\sqcup\rho ,
\]
where \(\rho\) partitions the slots of the remaining \(2(D-s)\) edges.
Lemma~\ref{lem:split} makes this a well-defined linear projection.
No retained block meets both a prescribed half and the outside slots.
In each retained partition the two column labels therefore lie in
a single connected component \(Q\) with exactly \(2s+1\) edges.

Which edge could have joined the two outputs in a term contributing
to this projection? Consider a product of two nonzero partition
components. Each block belongs to one copy of \(T\), and the joining
edge is the only edge between the copies. Since \(Q\) connects
\(u_1\) to \(u_2\), that edge must be a bridge of \(Q\) separating
them. Cutting it leaves two connected pieces, each containing its
column label and the output at the cut. No internal edge leaves
either piece, so each is the entire marked component of its copy.
By maximality each has at most \(s\) edges. Their edge counts sum
to \(2s\), so each has exactly \(s\).

Only one bridge divides the edges in this way. Cutting \(e_0\)
gives the prescribed halves. Any other bridge lies inside one half,
and cutting it leaves the opposite half attached to \(e_0\), with
at least \(s+1\) edges on that side. The argument includes \(s=0\)
and allows loops and parallel edges. The half containing \(u_1\)
belongs to the first copy, so its output is the tail of \(e_0\).
Thus \(\delta=+\) in every surviving term of \eqref{eq:bracket}.

It remains to distribute the outside edges. Assign any \(D-s\) of
the \(2(D-s)\) edges to the first copy. On each half the projection
fixes precisely the blocks of the marked component. The two outside
partitions are unrestricted and can be chosen independently. By the
product rule for partition components, the projected summand is
therefore the tensor product of two copies of \(P\), up to
permutations of whole edges.

Now contract every outside edge with the \emph{same} form \(Z_*\),
leaving the slots of \(Q\) free. Every distribution of the outside
edges gives \(C\otimes C\) in the same slot order and with the same
sign. In view of \eqref{eq:C} the projected identity becomes
\begin{equation}\label{eq:square}
               0=\binom{2(D-s)}{D-s}\, C\otimes C .
\end{equation}
The binomial coefficient is nonzero in \(K\), and \(C\otimes C\)
contains the square of a nonzero coordinate of \(C\). This proves
the claim by contradiction.

Finally, expand the partition components of \(T\) in basis products
and contract with \(Z\). Since the marks are separated, each product
contributes at most one to the rank over \(K(Z)\).
By Lemma~\ref{lem:split} and the basis count in its proof, there
are at most \(A(H_p(p!))=R(D)\) such products.
\end{proof}

\section{Complete families and stabilization}\label{sec:free}

The radical of the generic form supplies at most one direction.
To obtain a complete family, take instead the radicals of its
restrictions to the odd-dimensional members of a full flag.
Each new direction is then orthogonal to all the preceding ones.
For generic real covectors these directions occur in Oussa's
description of a Vergne polarization \cite[\S 3]{Oussa}. Over \(K\)
we choose polynomial representatives whose degrees are read off
from the flag.

\begin{proof}[Proof of Theorem~\ref{thm:free}]
For \(0\le j<b\), put
\(V_j=\langle e_1,\ldots,e_{2j+1}\rangle\), let \(Z_j=Z|_{V_j}\)
and let \(\omega_j\) be the coordinate volume form of \(V_j\).
Define \(v_j\in V_j\) by
\begin{equation}\label{eq:pf}
               \iota_{v_j}\omega_j=\frac{Z_j^{\wedge j}}{j!}.
\end{equation}
Contraction with \(\omega_j\) identifies \(V_j\) with
\(\Lambda^{2j}V_j^*\). Hence the coordinates of \(v_j\) are homogeneous
polynomials of degree \(j\), with \(v_0=e_1\). More explicitly,
\[
             (v_j)_i=(-1)^{i-1}\Pf(Z_j^{\widehat i})
             \qquad (1\le i\le 2j+1),
\]
where the hat denotes deletion of row and column \(i\). Indeed,
in the expansion of the wedge product each perfect matching occurs
with its sign in \(j!\) orders. The empty Pfaffian is \(1\).

To see that this vector belongs to the radical, note that
\(\dim V_j=2j+1\) implies \(Z_j^{\wedge(j+1)}=0\).
Contracting with \(w\in V_j\) gives \(j+1\) equal terms. Division by
\(j+1\) yields \((\iota_w Z_j)\wedge Z_j^{\wedge j}=0\). Now use
\(\alpha\wedge\iota_v\omega_j=\alpha(v)\omega_j\) for a one-form
\(\alpha\). Taking \(\alpha=\iota_w Z_j\) in \eqref{eq:pf}, we obtain
\(Z_j(w,v_j)=0\). Since \(i\le j\) implies \(v_i\in V_j\), the
\(v_j\) are mutually isotropic.

Independence follows by a single specialization. Put
\(z_{12}=z_{34}=\cdots=1\) on consecutive disjoint pairs and set all
other upper entries equal to zero. In \(V_j\) only the index
\(2j+1\) is unmatched, so \(v_j=e_{2j+1}\). Thus the minor on the
odd rows specializes to one and is nonzero over \(K(Z)\).

Together with the \(N\) central coordinates, the polynomials
\[
                   x(v_0),\ x(v_1),\ \ldots,\ x(v_{b-1})
\]
form a complete family by the proof of Proposition~\ref{prop:reduction}.
Their respective degrees are \(1,2,\ldots,b\). Truncating the family
at degree \(d\) gives the lower bound in \eqref{eq:main}.

Put \(D=d-1\). By homogenization as in Section~\ref{sec:red} and
Lemma~\ref{lem:rank}, we have \(r_D(n)\le R(D)\) for \(n\ge2\)
and \(D\ge1\). In the remaining cases use \(r_D(1)=r_0(n)=1\)
and \(R(0)=1\). Together with \(r_D(n)\le b\) and \eqref{eq:reduce}
this gives the upper bound. In particular, if \(n>2R(d-1)\), then
\(b>R(d-1)\), whence \(m_d(L_n)<c(L_n)\) and \(d(L_n)>d\).

Fix \(D\). Extending the columns by zero and using only the old
variables shows that \(r_D(n)\) is nondecreasing in \(n\). It must
therefore stabilize. To give a threshold, it suffices to see how
many indices we need to retain a nonzero minor of maximal order.

Take a matrix attaining \(t=r_D(n)\ge1\) and fix a nonzero
\(t\times t\) minor. Choose a monomial with nonzero coefficient
in this minor. Its degree is at most \(Dt\). Retain the \(t\) row
indices of the minor and both indices of each variable in the
monomial. The resulting set \(J\) has at most \(t+2Dt=(2D+1)t\)
elements. Set \(z_{ij}=0\) whenever \(i\) or \(j\) lies outside
\(J\) and project the columns onto the coordinates in \(J\).
The chosen coefficient is unchanged, since specialization either
kills a monomial or leaves it intact. Isotropy is preserved as
well, since the discarded rows and columns of \(Z\) are zero.

Consequently \(t\le r_D(|J|)\) and \(|J|\le(2D+1)R(D)\).
For \(n\ge(2D+1)R(D)\), monotonicity gives
\(r_D(n)\le r_D((2D+1)R(D))\le r_D(n)\).
Now use \(2D+1=2d-1\) and \eqref{eq:reduce}.
\end{proof}

\section{Extensions of bounded codimension}\label{sec:ext}

Suppose that \(L_n\) is a subalgebra of a larger Lie algebra.
Projecting an isotropic space of differentials onto the subalgebra
can destroy isotropy, since the complementary coordinates may
contribute to the bracket. The intersection with the subalgebra
is still isotropic, and the loss of dimension is at most the
codimension. We need to control the degrees of polynomial vectors
spanning this intersection.

\begin{proposition}\label{prop:codim}
Suppose that \(\h\) contains \(L_n\) as a Lie subalgebra of codimension
\(a\). For every \(d\ge1\),
\begin{equation}\label{eq:extension}
 m_d(\h)\le N+a+R\bigl((a+1)(d-1)\bigr),\qquad
 c(\h)\ge N+b .
\end{equation}
\end{proposition}

\begin{proof}
Choose a vector space complement \(Y\) to \(L_n\), with dual
coordinates \(y_1,\ldots,y_a\), and let \(\xi=(x,Z,y)\) be the
generic covector. Take a finite family in involution of degree at
most \(d\) and transcendence degree \(t\). Over \(K(x,Z,y)\) its
differentials span a space \(W\) of dimension \(t\) by the
differential criterion. This space is isotropic for \(B_\xi\),
since the Leibniz rule gives \(\{f,g\}(\xi)=B_\xi(df_\xi,dg_\xi)\).

Put \(D=d-1\) and let \(j\le a\) be the rank of the \(y\)-rows
of the differential matrix. The kernel of the projection of \(W\)
to \(Y\) over the function field has dimension \(t-j\). To span it
by polynomial vectors, choose \(j\) pivot columns \(w_1,\ldots,w_j\)
and \(j\) of these rows with minor \(\Delta\ne0\). Replace each
remaining column \(w\) by
\[
               w'=\Delta w-\sum_{i=1}^j\Delta_i(w)w_i ,
\]
where \(\Delta_i(w)\) is the determinant obtained by replacing
the \(i\)-th pivot column by \(w\) on the chosen rows. For \(j=0\)
put \(\Delta=1\). By Cramer's rule the new columns vanish on the
chosen rows and hence on all \(y\)-rows. Since \(\Delta\ne0\),
the pivots and the new columns still span \(W\). The images of
the pivots in \(Y\) are independent, so the new columns alone span
the kernel.

Each multiplier has degree at most \(jD\), whence the entries of
\(w'\) have degree at most \((j+1)D\). The new columns need no longer
be differentials. They do, however, pair to zero by bilinearity
and belong to \(L_n\) over the function field. Projection to \(V\)
now costs at most \(N\) in rank and yields a matrix satisfying
\eqref{eq:iso}, since \(B_\xi|_{L_n}\) pairs only the \(V\)-components.
Here we use only that \(L_n\) is a subalgebra. Specialize \(x,y\)
at a common point preserving the rank as in Section~\ref{sec:red}.
Since \((j+1)D\le(a+1)D\), we obtain
\[
             t-j-N\le r_{(a+1)D}(n)\le R((a+1)D).
\]
The bound on \(m_d(\h)\) follows from \(j\le a\). For the other
inequality, adjoining \(a\) rows and \(a\) columns to the matrix of
\(B_\xi|_{L_n}\) increases its rank by at most \(2a\). Hence
\[
 c(\h)=\dim\h-\tfrac12\max_\xi\rank B_\xi
 \ \ge\ (n+N+a)-\tfrac12(2\lfloor n/2\rfloor+2a)=N+b .\qedhere
\]
\end{proof}

For fixed degree and bounded codimension, the gap between the two
bounds tends to infinity with the number of free generators. In the
extension by the grading derivation the maximal rank increases by
exactly two, so the transcendence degree required for completeness
stays the same.

\begin{proof}[Proof of Theorem~\ref{thm:sol}]
The action of \(h\) is a derivation since brackets of two vectors
in \(V\) have weight two. The successive derived algebras are
\(L_n\), \(\Lambda^2V\) and zero, whereas every term of the lower
central series contains \(V\), since \([h,V]=V\). An element
commuting with \(h\) belongs to \(Kh\), and if it also commutes
with \(V\), it vanishes.

Take \(x=0\) and \(Z\) of maximal rank. Then \(h\) is orthogonal
to \(V\) and pairs by the nonzero functional \(2Z\) with
\(\Lambda^2V\), since \(n\ge2\). This adds a rank-two block to
the form on \(V\), attaining the largest possible rank increase.
Thus the maximal rank is \(2\lfloor n/2\rfloor+2\) and
\(c(\sol_n)=N+b\). Although the \(z_{ij}\) now have weight two
under \(h\), the bracket on \(S(L_n)\) is unchanged. Under the
inclusion \(S(L_n)\subset S(\sol_n)\) the family constructed in
Section~\ref{sec:free} remains in involution and algebraically
independent. It is therefore complete in \(S(\sol_n)\).

Finally, apply \eqref{eq:extension} with \(a=1\). For fixed \(d\)
the bound \(m_d(\sol_n)-N\le1+R(2d-2)\) falls short of \(b\) for all
sufficiently large \(n\). In particular, for \(n=2R(2k-4)+3\) we have
\(b=R(2k-4)+2\), so \(m_{k-1}(\sol_n)\le c(\sol_n)-1\) and
\(d(\sol_n)\ge k\).
\end{proof}

\begin{samepage}
\section*{Finite checks}

The companion program \texttt{verify.py} uses exact integer and
rational arithmetic. It recovers factors by contracting two
four-slot relations and enumerates the admissible joining edges and
orientations for all connected marked partitions with \(0\le s\le D\le3\).
It also evaluates the signed sum on path examples through \(D=5\).
For \(1\le n\le10\) it checks the Pfaffian brackets and Jacobian ranks,
and for \(2\le n\le10\) it checks the alternating ranks of the
extensions. A separate seven-dimensional example tests the elimination
in Proposition~\ref{prop:codim}. The recursion is evaluated with a
cutoff. The proofs for arbitrary \(n\) and \(D\) are independent of
these computations.\par
\end{samepage}

\section*{Formalization}

A companion Lean~4 archive,
\texttt{\small unbounded-\allowbreak poisson-\allowbreak complete-\allowbreak generator-\allowbreak degree-\allowbreak lie-\allowbreak algebras-\allowbreak lean4-\allowbreak v101.\allowbreak tar.\allowbreak gz},
accompanies this release. Built on Lean~4.35.0 and Mathlib commit
\texttt{\small 56a00585}, the development \texttt{\small Poisson.Paper}
comprises 55 modules, 32 exported roots, and 28{,}242 kernel
declarations. Over an arbitrary field \texttt{\small [Field k]} of
characteristic zero \texttt{\small [CharZero k]}, it formalizes all
six numbered results of the paper: Theorem~\ref{thm:free}
(\texttt{\small freeFamily}), Theorem~\ref{thm:sol}
(\texttt{\small solvableFamily}), Proposition~\ref{prop:reduction}
(\texttt{\small reduction}), Lemma~\ref{lem:split}
(\texttt{\small separation}), Lemma~\ref{lem:rank}
(\texttt{\small alternatingRank}), and Proposition~\ref{prop:codim}
(\texttt{\small codimension}).

The main theorems \texttt{freeFamily} and \texttt{solvableFamily} are
stated in the canonical coordinate basis, with basis independence
proved separately in \texttt{Coordinates.lean}; the isotropic flag in
the lower-bound construction extracts primitive factors of adjugate
columns rather than expanding Pfaffians explicitly. The archive's
\texttt{SCOPE.md} maps each numbered statement to its Lean declaration
and hypotheses, while the finite arithmetic checks in
\texttt{verify.py} lie outside the Lean development.

\section*{AI Disclosure}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}